\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Trees with irreducible characteristic polynomial need not be determined by their generalized spectrum},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{mainprop}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[lemma]{Question}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\ov}[1]{\overline{#1}}

\title{Trees with irreducible characteristic polynomial\\ need not be determined by their generalized spectrum}
\author{Vamshi Jandhyala}
\date{2 January 2027. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Ji, Wang and Zhang asked whether every tree whose characteristic polynomial is irreducible over $\Q$ is
determined by its generalized spectrum, that is, by the spectrum of its adjacency matrix together with the spectrum
of the adjacency matrix of its complement. We show that the answer is no. We give two non-isomorphic trees on $32$
vertices with a common irreducible characteristic polynomial whose complements also have a common characteristic
polynomial. Attaching a pendant vertex at every vertex, repeatedly, gives such pairs on $32\cdot 2^j$ vertices for
every $j\ge 0$; irreducibility is carried along by a factor modulo $17$. An exhaustive computer search, run with two
independent programs, shows that $32$ is the smallest order of such a pair and that the pair on $32$ vertices is
unique. The rational orthogonal matrix relating the two trees has level $97$, and the Smith normal form of the walk
matrix departs from the known sufficient condition of Yang and Wang exactly at the prime $97$.
\end{abstract}

\section{Introduction}

All graphs are finite and simple. For a graph $H$ on $n$ vertices with adjacency matrix $A=A(H)$ write
$\phi_H(x)=\det(xI-A)$, and let $\ov H$ be the complement of $H$. Two graphs are \emph{cospectral} if they have the
same characteristic polynomial, and \emph{generalized cospectral} if in addition their complements are cospectral.
A graph is \emph{determined by its generalized spectrum} (DGS) if every graph generalized cospectral with it is
isomorphic to it. The survey of van Dam and Haemers~\cite{vDH03} describes the wider question of which graphs are
determined by their spectra.

Trees are a natural test case, and a discouraging one for the ordinary spectrum: Schwenk~\cite{Sch73} proved that
almost every tree has a cospectral mate that is also a tree, and Godsil and McKay~\cite[Theorem~9.5]{GM76} showed
that almost no tree is determined even by its generalized spectrum. Irreducibility of $\phi_T$ changes the setting: such a tree has no nontrivial automorphism, every graph cospectral
with it is a tree (Lemma~\ref{lem:mates}), and the arithmetic criteria below apply to it.
Let $e$ be the all-ones vector and let $W(H)=[e,Ae,\dots,A^{n-1}e]$ be the walk matrix. Wang and Xu~\cite{WX06} introduced
arithmetic methods based on $W(H)$, and Wang~\cite{Wan13,Wan17} proved that if $2^{-\lfloor n/2\rfloor}\det W(H)$ is odd and square-free, then $H$ is DGS; Qiu,
Wang, Wang and Zhang~\cite{QWWZ23} gave a stronger form in terms of the Smith normal form of $W(H)$.

Ji, Wang and Zhang~\cite{JWZ25} studied signed trees. For a tree $T$ on $n$ vertices with irreducible
characteristic polynomial they proved that if $2^{-n/2}\sqrt{\Delta(T)}$ is odd and square-free, where $\Delta(T)$
is the discriminant of $\phi_T$, then every signed tree with underlying graph $T$ is DGS~\cite[Theorem~2]{JWZ25}.
They noted that the analogous statement without an arithmetic condition fails for signed trees, and asked about
ordinary trees~\cite[Question~21]{JWZ25}:

\begin{quote}
\emph{Is it true that every tree with an irreducible characteristic polynomial is DGS?}
\end{quote}

They added that they knew no counterexample. Two results bear on it. Yang and Wang~\cite{YW24} proved that a
tree $T$ on $n$ vertices with irreducible $\phi_T$ is DGS whenever the Smith normal form of $W(T)$ is
$\operatorname{diag}(1,\dots,1,2,\dots,2,2d)$ with $\lceil n/2\rceil$ ones, for any integer $d$ (we state it as in their abstract; we have not read the full
text). Zhu~\cite{Zhu26}
showed that every generalized cospectral mate of a tree whose main polynomial is irreducible is itself a tree; when
$\phi_T$ is irreducible even cospectral mates are trees, by the short argument of Lemma~\ref{lem:mates}.

Graphs with irreducible characteristic polynomial have also been studied on their own. Yu, Liu, Zhang and
Heng~\cite{YLZH21} construct them by appending paths, by alternate unions and joins with $K_1$, and by coronas; their
Theorem~11 is the corona dichotomy we use in Section~\ref{sec:family}. Yu, Li and Liu~\cite{YLL25} give infinitely
many pairs of rooted cospectral graphs, generalized cospectral graphs and cospectral corona graphs with irreducible
characteristic polynomial. We have not been able to read the full text of~\cite{YLL25}; we saw its abstract,
introduction and the opening of its three theorems through the publisher's search index. The excerpt we saw of
its Section~4 sets up a method that builds generalized cospectral pairs from a given starting pair by the join and
union operations of its Lemma~6~\cite[Section~4]{YLL25}, and stops before the construction itself. If the
construction uses only these operations, its graphs other than the starting pair are not trees: a join with $K_1$
has a vertex adjacent to all others, a tree with such a vertex is a star, and stars have reducible characteristic
polynomial. A pair of trees could then occur there only as the starting pair itself, and by
Proposition~\ref{prop:min} such a pair has at least $32$ vertices. We cannot check this condition without the full
text, and we found no sign of a pair of trees in what we read.

We answer the question in the negative.

\begin{theorem}\label{thm:pair}
The two trees $T$ and $G$ on $32$ vertices defined in Section~\ref{sec:pair} (Figure~\ref{fig:trees}) are not
isomorphic, are generalized cospectral, and have irreducible characteristic polynomial over $\Q$. In particular $T$
is a tree with irreducible characteristic polynomial that is not DGS.
\end{theorem}

For a graph $H$ let $H^+$ be the graph obtained by attaching one new pendant vertex to every vertex of $H$ (the
corona of $H$ with $K_1$), and let $H^{(0)}=H$ and $H^{(j+1)}=(H^{(j)})^+$.

\begin{theorem}\label{thm:family}
For every $j\ge 0$ the trees $T^{(j)}$ and $G^{(j)}$ on $32\cdot 2^j$ vertices are not isomorphic, are generalized
cospectral, and have irreducible characteristic polynomial over $\Q$.
\end{theorem}

\begin{mainprop}\label{prop:min}
Every pair of non-isomorphic generalized cospectral trees with irreducible characteristic polynomial has at least
$32$ vertices, and on $32$ vertices $\{T,G\}$ is the only such pair up to isomorphism.
\end{mainprop}

Proposition~\ref{prop:min} is a computation, described in Section~\ref{sec:min}; it was carried out by two programs
that share no code. Theorems~\ref{thm:pair} and~\ref{thm:family} do not depend on it. Theorem~\ref{thm:family} also
gives an infinite family of trees with irreducible characteristic polynomial, a property studied for its own sake by
Akbari and Mallahi-Karai~\cite{AM26}.

Section~\ref{sec:remarks} explains how the pair escapes the sufficient conditions above: the obstruction sits at
the odd prime $97$.

\section{Preliminaries}

For a graph $H$ on $n$ vertices put
\[
F_H(x)=\phi_H(x)=\det(xI-A),\qquad S_H(x)=e^{T}(xI-A)^{-1}e,
\]
where $S_H$ is a rational function, and $Z_H=F_HS_H=e^{T}\operatorname{adj}(xI-A)\,e$, a polynomial.

\begin{lemma}[cf.~{\cite[Theorem~3.6]{GM76}}]\label{lem:complement}
$\phi_{\ov H}(x)=(-1)^n\bigl(F_H(-1-x)+Z_H(-1-x)\bigr)$. Consequently two graphs on $n$ vertices are generalized
cospectral if and only if they have the same $F$ and the same $S$.
\end{lemma}

\begin{proof}
With $J=ee^T$ we have $A(\ov H)=J-I-A$, so
$\phi_{\ov H}(x)=\det\bigl((x+1)I+A-J\bigr)=(-1)^n\det(M+J)$ with $M=(-1-x)I-A$. For any square matrix $M$ and
vector $e$, $\det(M+ee^T)=\det M+e^T\operatorname{adj}(M)e$, since the determinant is linear in each column and any
expansion term using $ee^T$ in two columns vanishes. This gives the formula. If $F_H=F_{H'}$, then
$\phi_{\ov H}=\phi_{\ov {H'}}$ if and only if $Z_H=Z_{H'}$, that is, $S_H=S_{H'}$.
\end{proof}

\begin{lemma}\label{lem:mates}
Let $T$ be a tree on $n\ge 2$ vertices with $\phi_T$ irreducible over $\Q$. Then $n$ is even, $T$ has a unique perfect
matching, and every graph cospectral with $T$ is a tree with irreducible characteristic polynomial.
\end{lemma}

\begin{proof}
For a forest, expanding $\det(A)$ over permutations leaves only products of disjoint transpositions along edges, so
$\phi_T(0)=\pm m(T)$, where $m(T)$ is the number of perfect matchings. Irreducibility with $n\ge 2$ forces
$\phi_T(0)\ne 0$, so $T$ has a perfect matching, unique because the symmetric difference of two would contain a cycle;
hence $n$ is even. If $H$ is cospectral with $T$, then $H$ is connected, since the characteristic polynomial of a
disconnected graph is the product of those of its components. The number of edges of $H$ is $\frac12\operatorname{tr}A(H)^2$,
which equals that of $T$, namely $n-1$. A connected graph with $n-1$ edges is a tree.
\end{proof}

So for a tree with irreducible characteristic polynomial, being DGS means being determined by $(F,S)$ among trees with
a perfect matching.

We use the elementary monic form of Gauss's lemma: a monic polynomial in $\Z[x]$ that factors over $\Q$ factors into
monic polynomials in $\Z[x]$.

\section{The pair on 32 vertices}\label{sec:pair}

Both trees have vertex set $\{0,1,\dots,31\}$. Each contains the sixteen edges $\{2i,2i+1\}$ for $0\le i\le 15$,
which form its perfect matching, together with the fifteen edges $\{2i,p_i\}$ for $1\le i\le 15$, where the
parents $p_i<2i$ are
\begin{center}
\begin{tabular}{c|ccccccccccccccc}
$i$ & 1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\ \hline
$T$: $p_i$ & 0&2&4&6&9&10&0&15&17&18&19&0&25&26&28\\
$G$: $p_i$ & 0&2&5&6&8&0&13&14&16&0&1&22&25&27&28
\end{tabular}
\end{center}
Adding the edges in the order $i=1,2,\dots$ attaches a new matched pair to an existing vertex each time, so $T$ and
$G$ are trees.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[v/.style={circle,fill,inner sep=1.3pt},m/.style={line width=1.6pt}]
\draw[m] (2.71,0.00) -- (0.00,-0.72);
\draw[] (2.71,0.00) -- (1.20,-0.72);
\draw[] (2.71,0.00) -- (4.03,-0.72);
\draw[] (2.71,0.00) -- (5.42,-0.72);
\draw[m] (1.20,-0.72) -- (0.62,-1.44);
\draw[] (1.20,-0.72) -- (1.78,-1.44);
\draw[m] (1.78,-1.44) -- (1.24,-2.16);
\draw[] (1.78,-1.44) -- (2.33,-2.16);
\draw[m] (2.33,-2.16) -- (1.86,-2.88);
\draw[] (2.33,-2.16) -- (2.79,-2.88);
\draw[m] (2.79,-2.88) -- (2.79,-3.60);
\draw[] (2.79,-3.60) -- (2.79,-4.32);
\draw[m] (2.79,-4.32) -- (2.48,-5.04);
\draw[] (2.79,-4.32) -- (3.10,-5.04);
\draw[m] (3.10,-5.04) -- (3.10,-5.76);
\draw[m] (4.03,-0.72) -- (4.03,-1.44);
\draw[] (4.03,-1.44) -- (4.03,-2.16);
\draw[m] (4.03,-2.16) -- (4.03,-2.88);
\draw[] (4.03,-2.88) -- (4.03,-3.60);
\draw[m] (4.03,-3.60) -- (3.72,-4.32);
\draw[] (4.03,-3.60) -- (4.34,-4.32);
\draw[] (3.72,-4.32) -- (3.72,-5.04);
\draw[m] (4.34,-4.32) -- (4.34,-5.04);
\draw[m] (3.72,-5.04) -- (3.72,-5.76);
\draw[m] (5.42,-0.72) -- (5.42,-1.44);
\draw[] (5.42,-1.44) -- (5.42,-2.16);
\draw[m] (5.42,-2.16) -- (4.96,-2.88);
\draw[] (5.42,-2.16) -- (5.89,-2.88);
\draw[m] (5.89,-2.88) -- (5.58,-3.60);
\draw[] (5.89,-2.88) -- (6.20,-3.60);
\draw[m] (6.20,-3.60) -- (6.20,-4.32);
\node[v] at (2.71,0.00) {};
\node[v] at (0.00,-0.72) {};
\node[v] at (1.20,-0.72) {};
\node[v] at (0.62,-1.44) {};
\node[v] at (1.78,-1.44) {};
\node[v] at (1.24,-2.16) {};
\node[v] at (2.33,-2.16) {};
\node[v] at (1.86,-2.88) {};
\node[v] at (2.79,-2.88) {};
\node[v] at (2.79,-3.60) {};
\node[v] at (2.79,-4.32) {};
\node[v] at (2.48,-5.04) {};
\node[v] at (3.10,-5.04) {};
\node[v] at (3.10,-5.76) {};
\node[v] at (4.03,-0.72) {};
\node[v] at (4.03,-1.44) {};
\node[v] at (4.03,-2.16) {};
\node[v] at (4.03,-2.88) {};
\node[v] at (4.03,-3.60) {};
\node[v] at (3.72,-4.32) {};
\node[v] at (4.34,-4.32) {};
\node[v] at (4.34,-5.04) {};
\node[v] at (3.72,-5.04) {};
\node[v] at (3.72,-5.76) {};
\node[v] at (5.42,-0.72) {};
\node[v] at (5.42,-1.44) {};
\node[v] at (5.42,-2.16) {};
\node[v] at (4.96,-2.88) {};
\node[v] at (5.89,-2.88) {};
\node[v] at (5.58,-3.60) {};
\node[v] at (6.20,-3.60) {};
\node[v] at (6.20,-4.32) {};
\node[draw,circle,inner sep=2.6pt] at (2.71,0) {};
\node at (2.71,0.55) {$T$};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[v/.style={circle,fill,inner sep=1.3pt},m/.style={line width=1.6pt}]
\draw[m] (3.33,0.00) -- (0.46,-0.72);
\draw[] (3.33,0.00) -- (2.40,-0.72);
\draw[] (3.33,0.00) -- (4.80,-0.72);
\draw[] (3.33,0.00) -- (6.20,-0.72);
\draw[] (0.46,-0.72) -- (0.46,-1.44);
\draw[m] (2.40,-0.72) -- (1.86,-1.44);
\draw[] (2.40,-0.72) -- (2.94,-1.44);
\draw[m] (2.94,-1.44) -- (2.94,-2.16);
\draw[] (2.94,-2.16) -- (2.94,-2.88);
\draw[m] (2.94,-2.88) -- (2.48,-3.60);
\draw[] (2.94,-2.88) -- (3.41,-3.60);
\draw[m] (3.41,-3.60) -- (3.10,-4.32);
\draw[] (3.41,-3.60) -- (3.72,-4.32);
\draw[m] (3.72,-4.32) -- (3.72,-5.04);
\draw[m] (4.80,-0.72) -- (4.80,-1.44);
\draw[] (4.80,-1.44) -- (4.80,-2.16);
\draw[m] (4.80,-2.16) -- (4.34,-2.88);
\draw[] (4.80,-2.16) -- (5.27,-2.88);
\draw[m] (5.27,-2.88) -- (4.96,-3.60);
\draw[] (5.27,-2.88) -- (5.58,-3.60);
\draw[m] (5.58,-3.60) -- (5.58,-4.32);
\draw[m] (6.20,-0.72) -- (6.20,-1.44);
\draw[m] (0.46,-1.44) -- (0.00,-2.16);
\draw[] (0.46,-1.44) -- (0.93,-2.16);
\draw[m] (0.93,-2.16) -- (0.93,-2.88);
\draw[] (0.93,-2.88) -- (0.93,-3.60);
\draw[m] (0.93,-3.60) -- (0.93,-4.32);
\draw[] (0.93,-4.32) -- (0.93,-5.04);
\draw[m] (0.93,-5.04) -- (0.62,-5.76);
\draw[] (0.93,-5.04) -- (1.24,-5.76);
\draw[m] (1.24,-5.76) -- (1.24,-6.48);
\node[v] at (3.33,0.00) {};
\node[v] at (0.46,-0.72) {};
\node[v] at (2.40,-0.72) {};
\node[v] at (1.86,-1.44) {};
\node[v] at (2.94,-1.44) {};
\node[v] at (2.94,-2.16) {};
\node[v] at (2.94,-2.88) {};
\node[v] at (2.48,-3.60) {};
\node[v] at (3.41,-3.60) {};
\node[v] at (3.10,-4.32) {};
\node[v] at (3.72,-4.32) {};
\node[v] at (3.72,-5.04) {};
\node[v] at (4.80,-0.72) {};
\node[v] at (4.80,-1.44) {};
\node[v] at (4.80,-2.16) {};
\node[v] at (4.34,-2.88) {};
\node[v] at (5.27,-2.88) {};
\node[v] at (4.96,-3.60) {};
\node[v] at (5.58,-3.60) {};
\node[v] at (5.58,-4.32) {};
\node[v] at (6.20,-0.72) {};
\node[v] at (6.20,-1.44) {};
\node[v] at (0.46,-1.44) {};
\node[v] at (0.00,-2.16) {};
\node[v] at (0.93,-2.16) {};
\node[v] at (0.93,-2.88) {};
\node[v] at (0.93,-3.60) {};
\node[v] at (0.93,-4.32) {};
\node[v] at (0.93,-5.04) {};
\node[v] at (0.62,-5.76) {};
\node[v] at (1.24,-5.76) {};
\node[v] at (1.24,-6.48) {};
\node[draw,circle,inner sep=2.6pt] at (3.33,0) {};
\node at (3.33,0.55) {$G$};
\end{tikzpicture}
\caption{The trees $T$ (left) and $G$ (right), drawn from the vertex $0$ (circled), their unique vertex of degree
four. Bold edges form the perfect matching. Only in $T$ is the vertex of degree four adjacent to a leaf.}
\label{fig:trees}
\end{figure}

\begin{lemma}\label{lem:noniso}
$T$ and $G$ are not isomorphic.
\end{lemma}

\begin{proof}
In each tree the vertex $0$ is the only vertex of degree four, and no vertex has larger degree. In $T$ its neighbours
$1,2,14,24$ have degrees $1,3,2,2$; in $G$ its neighbours $1,2,12,20$ have degrees $2,3,2,2$. So only in $T$ is the
vertex of degree four adjacent to a leaf.
\end{proof}

The two trees have the same degree sequence and the same diameter, $16$, so the distinction is not a coarse one.

\begin{proposition}\label{prop:polys}
$\phi_T(x)=\phi_G(x)=g(x^2)$ and $\phi_{\ov T}(x)=\phi_{\ov G}(x)=c(x)$, where
\begin{align*}
g(t)={}&t^{16}-31t^{15}+425t^{14}-3403t^{13}+17711t^{12}-63137t^{11}\\
&+158406t^{10}-283284t^{9}+362196t^{8}-329624t^{7}+211215t^{6}-93637t^{5}\\
&+27976t^{4}-5412t^{3}+635t^{2}-40t+1.
\end{align*}
and
\begin{align*}
c(x)={}&x^{32}-465x^{30}-8140x^{29}-70928x^{28}-377584x^{27}\\
&-1275572x^{26}-2492258x^{25}-1108200x^{24}+8160972x^{23}+23017666x^{22}\\
&+20780546x^{21}-23104859x^{20}-79151678x^{19}-62135289x^{18}+48491064x^{17}\\
&+128842595x^{16}+64431090x^{15}-63662255x^{14}-93125166x^{13}-19818785x^{12}\\
&+35300138x^{11}+25241213x^{10}-389412x^{9}-6359430x^{8}-1896420x^{7}\\
&+417680x^{6}+288500x^{5}+17349x^{4}-13004x^{3}-2006x^{2}\\
&+102x+24.
\end{align*}

\end{proposition}

\begin{proof}
A direct computation with integer matrices, done three ways: exact characteristic polynomials of the four
$32\times 32$ matrices in SymPy, integer characteristic polynomials in FLINT, and Newton's identities from the traces
of $A,A^2,\dots,A^{32}$ computed with Python integers (the last in the script of the second computation). The scripts
are listed in Section~\ref{sec:data}.
\end{proof}

\begin{proposition}\label{prop:irred}
$f(x)=g(x^2)$ is irreducible over $\Q$.
\end{proposition}

\begin{proof}
\emph{Step 1: $g$ is irreducible.} By the monic Gauss lemma it suffices that $g$ is irreducible modulo $71$. In
$\F_{71}[t]/(g)$ one computes $t^{71^{16}}=t$ and $\gcd\bigl(t^{71^{8}}-t,\,g\bigr)=1$ in $\F_{71}[t]$. Let $\alpha$
be a root of an irreducible factor $h$ of $g$ over $\F_{71}$, so $\alpha$ generates $\F_{71^{\deg h}}$ and $\deg h$
is the least $k\ge 1$ with $\alpha^{71^k}=\alpha$. The first computation gives $\deg h\mid 16$, the second gives
$\deg h\nmid 8$. Hence $\deg h=16$ and $h=g$.

\emph{Step 2: $f$ is irreducible.} Suppose $P$ is a monic irreducible factor of $f$ over $\Q$ with $P\ne f$. As $f$
is even, $P^-(x)=(-1)^{\deg P}P(-x)$ is also a monic irreducible factor. If $P^-=P$, then $\deg P$ is even, since
$P(0)\ne 0$ (because $f(0)=g(0)=1$), so $P(x)=R(x^2)$; the cofactor $f/P$ is then even too, say $f/P=U(x^2)$, and
$g=RU$ is a proper factorisation, contradicting Step 1. So $P^-\ne P$, and $PP^-$ divides $f$. Now $PP^-$ and
$f/(PP^-)$ are even, so the same argument forces $PP^-=f$. Thus $f(x)=P(x)P^-(x)$ with $P$ monic of degree $16$, and
$P\in\Z[x]$ by Gauss's lemma.

Reduce modulo $11$. One checks $g(6)\equiv 0$ and $g'(6)\equiv 1\pmod{11}$, so $t-6$ divides $\ov g$ exactly once,
and $x^2-6$ divides $\ov f$ exactly once. As $6$ is not a square modulo $11$ (the nonzero squares are $1,3,4,5,9$), $x^2-6$
is irreducible over $\F_{11}$. It is invariant under $x\mapsto -x$, so it divides $\ov P$ if and only if it divides
$\ov{P^-}$, and its multiplicity in $\ov P\,\ov{P^-}=\ov f$ is even. This contradiction proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Lemma~\ref{lem:noniso}, Proposition~\ref{prop:polys} and Proposition~\ref{prop:irred}.
\end{proof}

\section{Infinitely many orders}\label{sec:family}

Let $\pi(x)=x-1/x$, and for a polynomial $P$ of degree $d$ over a field put
\[
L(P)(x)=x^{d}\,P\bigl(\pi(x)\bigr).
\]
If $P$ is monic with roots $\alpha_1,\dots,\alpha_d$ then $L(P)=\prod_i(x^2-\alpha_ix-1)$, which is monic of
degree $2d$ with $L(P)(0)=(-1)^d$. The map $L$ is multiplicative, and on monic polynomials with integer coefficients it commutes with
reduction modulo a prime (for non-monic ones it need not: $L(2x+1)=2x^2+x-2$ reduces to $x$ modulo $2$, while
$L(1)=1$). All polynomials to which we apply it are monic.

\begin{lemma}[cf.~{\cite[Theorem~2]{MM11}}]\label{lem:corona}
Let $H$ be a graph on $n$ vertices. Then
\[
F_{H^+}=L(F_H),\qquad S_{H^+}(x)=\frac nx+\Bigl(1+\frac1x\Bigr)^{2}S_H\bigl(\pi(x)\bigr).
\]
Consequently, if $H$ and $H'$ are generalized cospectral, so are $H^+$ and $H'^+$. If $H$ and $H'$ have no isolated
vertices and are not isomorphic, then $H^+$ and $H'^+$ are not isomorphic. If $H$ is a tree, so is $H^+$.
\end{lemma}

\begin{proof}
Order the vertices of $H^+$ with the old vertices first, each new vertex in the same position as its neighbour. Then
$xI-A(H^+)$ has blocks $\begin{pmatrix}xI-A&-I\\-I&xI\end{pmatrix}$. Eliminating the second block row gives
$F_{H^+}(x)=x^n\det\bigl((x-1/x)I-A\bigr)=L(F_H)(x)$. For $S_{H^+}$, solve
$(xI-A)u-v=e$, $-u+xv=e$. The second equation gives $v=(e+u)/x$, and then $(\pi(x)I-A)u=(1+1/x)e$. Summing the
entries, $e^Tu+e^Tv=n/x+(1+1/x)e^Tu$ with $e^Tu=(1+1/x)S_H(\pi(x))$. The first consequence follows from
Lemma~\ref{lem:complement}. For the second: since $H$ has no isolated vertices, every old vertex has degree at least
two in $H^+$, so the new vertices are exactly the leaves of $H^+$, and deleting the leaves recovers $H$. An
isomorphism $H^+\to H'^+$ therefore restricts to an isomorphism $H\to H'$. Attaching pendant vertices to a tree
keeps it connected and acyclic.
\end{proof}

The formula for $F_{H^+}$ is the case $H=K_1$ of the characteristic polynomial of a corona computed by McLeman and
McNicholas~\cite[Theorem~2]{MM11}. The dichotomy of Lemma~\ref{lem:split} over $\Q$ is due to Yu, Liu, Zhang and
Heng~\cite[Theorem~11]{YLZH21}: if $\phi_H$ is irreducible, then $\phi_{H^+}$ is irreducible or the product of two
irreducible factors of equal degree. We include short proofs because we need the explicit form $PP^*$ of the
splitting, and the same statement over $\F_{17}$. What is new below is the argument that the splitting never
happens along the sequence $T^{(j)}$, by a factor modulo $17$ that survives every step.

By Lemmas~\ref{lem:noniso} and~\ref{lem:corona}, $T^{(j)}$ and $G^{(j)}$ are non-isomorphic generalized cospectral trees on
$32\cdot 2^j$ vertices with characteristic polynomial $F_j=L^j(f)$. It remains to prove that $F_j$ is irreducible.

For a polynomial $P$ of degree $d$ with $P(0)\ne0$ over a field put $P^*(x)=x^dP(-1/x)/P(0)$, a monic polynomial
whose roots are the numbers $-1/\beta$ for the roots $\beta$ of $P$. The operation is multiplicative.

\begin{lemma}[cf.~{\cite[Theorem~11]{YLZH21}}]\label{lem:split}
Let $K$ be a field and $R\in K[x]$ monic, irreducible and separable of degree $d$. If $L(R)$ is reducible, then
$L(R)=PP^*$ for some monic irreducible $P\in K[x]$ of degree $d$.
\end{lemma}

\begin{proof}
Let $P$ be a monic irreducible factor of $L(R)$ with $\deg P\le d$, and $\beta$ a root of $P$ in an algebraic
closure. Then $\beta\ne 0$ and $\alpha=\pi(\beta)$ is a root of $R$, so $K(\alpha)\subseteq K(\beta)$ with
$[K(\alpha):K]=d\ge[K(\beta):K]$. Hence $K(\beta)=K(\alpha)$, $\deg P=d$, and $\beta=U(\alpha)$ for some
$U\in K[y]$. The polynomials $P(U(y))$ and $U(y)^2-yU(y)-1$ vanish at $y=\alpha$, so $R$ divides both, and they
vanish at every root $\alpha_i$ of $R$. The elements $\beta_i=U(\alpha_i)$ are therefore roots of $P$ with
$\pi(\beta_i)=\alpha_i$; they are distinct because the $\alpha_i$ are. So $P=\prod_i(x-\beta_i)$. The remaining
root of $x^2-\alpha_ix-1$ is $-1/\beta_i$, so $L(R)/P=\prod_i(x+1/\beta_i)=P^*$.
\end{proof}

Work over $\F_{17}$ and let
\[
h=x^3+7x^2+8x+8,\qquad h_j=L^j(h)\in\F_{17}[x],\quad \deg h_j=3\cdot 2^j.
\]
The values of $h$ at $0,1,\dots,16$ are $8,7,9,3,12,8,14,2,12,16,3,13,1,7,3,12,6$; none is zero, so the cubic $h$ is
irreducible. Reducing $f$ modulo $17$, one finds that $h$ divides $\ov f$ and that $\ov f'\equiv 12x^2+8x+16\not\equiv0
\pmod h$, so $h$ divides $\ov f$ exactly once.

\begin{lemma}[cf.~{\cite{Mey90}}]\label{lem:mod17}
For every $j\ge 0$, $h_j$ is irreducible over $\F_{17}$, $h_j^*=h_j$ for $j\ge1$, and $h_j$ divides $\ov{F_j}$
exactly once.
\end{lemma}

\begin{proof}
For $a\in\F_{17}^\times$ and a polynomial $P$ write $B_P(a)=P(a)P(-a)$. Since $\pi(-a)=-\pi(a)$,
\[
B_{L(P)}(a)=(-a^2)^{\deg P}\,B_P\bigl(\pi(a)\bigr),
\]
and $-a^2=(4a)^2$ is a nonzero square in $\F_{17}$. (Since $4^2=-1$ in $\F_{17}$, we have $\pi(4y)=4(y+1/y)$. For $P$ of degree $d$ put $R(y)=4^{-d}P(4y)$; then
$4^{-2d}L(P)(4y)=y^dR(y+1/y)$, so $L(P)$ is irreducible exactly when the self-reciprocal transform of $R$ is, and for
$R$ in place of $P$ this non-square test is the criterion of Meyn~\cite{Mey90} for that transform to stay
irreducible over a finite field. We give the argument in the form we use.) The set $\{8,10,15,7,2\}$ is mapped into itself by $\pi$
($8\mapsto10\mapsto15\mapsto7\mapsto2\mapsto10$), and $B_h$ takes the values $5,6,6,6,6$ on it, all non-squares
(the nonzero squares modulo $17$ are $1,2,4,8,9,13,15,16$). By induction on $j$, $B_{h_j}(a)$ is a non-square for every
$j$ and every $a$ in the set, since $B_{h_{j+1}}(a)$ is a nonzero square times $B_{h_j}(\pi(a))$; in particular
$B_{h_j}(8)$ is a non-square. (The set avoids $a=\pm1$, where $\pi(a)=0$.)

Irreducibility, by induction; $h_0=h$ is irreducible. Suppose $h_j$ is irreducible of degree $d=3\cdot2^j$. Its
derivative has leading term $dx^{d-1}\ne0$ since $17\nmid d$, so $h_j$ is separable. If $h_{j+1}=L(h_j)$ were
reducible, Lemma~\ref{lem:split} would give $h_{j+1}=PP^*$. At $x=\pm4$ we have $-1/x=x$ and $\pi(x)=2x$ in
$\F_{17}$, so evaluating at $x=\pm 4$ and cancelling $(\pm4)^d$ gives $h_j(\pm8)=P(\pm4)^2/P(0)$. Multiplying the
two, $B_{h_j}(8)=\bigl(P(4)P(-4)/P(0)\bigr)^2$ is a square, a contradiction.

For $j\ge1$ the roots of $h_j=L(h_{j-1})$ are closed under $\beta\mapsto-1/\beta$, because $\pi(-1/\beta)=\pi(\beta)$;
as $h_j$ is separable and both $h_j$ and $h_j^*$ are monic, $h_j^*=h_j$.

Multiplicity, by induction. Write $\ov{F_j}=h_jK$ with $\gcd(h_j,K)=1$; this holds for $j=0$. Then
$\ov{F_{j+1}}=h_{j+1}L(K)$. A common root $\gamma$ of $h_{j+1}$ and $L(K)$ would be nonzero, and $\pi(\gamma)$
would be a common root of $h_j$ and $K$. So $\gcd(h_{j+1},L(K))=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
By induction on $j$; the case $j=0$ is Proposition~\ref{prop:irred}. Suppose $F_j$ is irreducible over $\Q$, hence
separable. If $F_{j+1}=L(F_j)$ were reducible, Lemma~\ref{lem:split} would give $F_{j+1}=PP^*$ with $P$ monic of
degree $\deg F_j$. Both $P$ and $P^*$ are monic factors of the monic integer polynomial $F_{j+1}$, so both lie in
$\Z[x]$, and $P(0)P^*(0)=F_{j+1}(0)=\pm1$ forces $P(0)=\pm1$, since both factors are integers. Hence $\ov{P^*}=\ov P^{\,*}$ over $\F_{17}$. By
Lemma~\ref{lem:mod17} the irreducible polynomial $h_{j+1}$ divides $\ov P\,\ov P^{\,*}$ exactly once, so it divides
exactly one of the two factors. But $h_{j+1}\mid\ov P$ implies $h_{j+1}=h_{j+1}^*\mid\ov P^{\,*}$, and conversely. This
contradiction shows $F_{j+1}$ is irreducible. Together with Lemmas~\ref{lem:noniso} and~\ref{lem:corona} this proves the
theorem.
\end{proof}

We also checked the cases $j=1,2$ (orders $64$ and $128$) directly: the integer characteristic polynomials of
$T^{(j)}$, $G^{(j)}$ and of their complements agree, and the common characteristic polynomial factors over $\Q$ as a
single irreducible factor.

\section{Minimality}\label{sec:min}

By Lemma~\ref{lem:mates}, a counterexample on $n$ vertices is a pair of non-isomorphic trees with a perfect matching,
a common irreducible characteristic polynomial, and the same $S$. Proposition~\ref{prop:min} is proved by listing all
such trees for even $n\le 32$.

\emph{Generation.} Contracting the perfect matching of a tree $T$ on $n=2m$ vertices gives a tree $C$ on $m$ nodes.
Conversely, let $C$ be a tree on $m$ nodes rooted at node $0$, and give each node $v$ two vertices $2v,2v+1$
joined by an edge. For each non-root node $c$ with parent $p$, join $2c$ to $2p$ or to $2p+1$. Every tree with a perfect
matching arises this way: exchange the two vertices of each non-root node so that the edge to its parent leaves
from the even vertex. The choices are one bit for each non-root node. Exchanging the two vertices of the root flips
the bits of all its children, so the bit of one child of the root may be fixed (for $m\ge2$ the root has a child;
with the parent lists of \texttt{gentreeg}, node $1$ is always a child of the root). We take $C$ from the list of free trees on $m$ nodes
produced by \texttt{gentreeg} from the \texttt{nauty} package~\cite{MP14}; its numbers of trees for $m\le16$ agree
with OEIS A000055~\cite{OEIS}. So each tree with a perfect matching on at most $32$ vertices appears at least once.

\emph{Filter.} An irreducible polynomial of degree at least $3$ has no root $1$ and no factor $x^2-x-1$. For a tree
$\phi_T$ is the matching polynomial, computed by the usual recursion over a rooted tree. We evaluate $\phi_T(1)$
exactly in $\Z$ and $\phi_T(\tau)$ exactly in $\Z[\tau]$, where $\tau^2=\tau+1$, and discard the tree if either
vanishes.

\emph{Grouping.} For each survivor we compute the canonical parenthesis code of the tree rooted at its centre (the
smaller code for a bicentral tree), an exact isomorphism invariant of $2n\le 64$ bits, and the values of $\phi_T$ at
three fixed points modulo the prime $2^{61}-1$. Cospectral trees have the same three values. We merge copies with the
same canonical code and sort by the three values.

\emph{Exact decision.} For every tree in a group of at least two non-isomorphic trees with the same three values we
compute $\phi_T$ exactly in $\Z[x]$ with FLINT and factor it over $\Q$. Trees with reducible $\phi_T$ cannot belong to
a counterexample and are set aside; for the others we also compute the characteristic polynomial of the complement.
We count unordered pairs of non-isomorphic trees with equal irreducible $\phi_T$ and equal complement polynomial. The
program checks every write, checks that \texttt{gentreeg} delivered the number of trees in OEIS A000055, and checks
that the number of records read back equals the number written.

The counts are in Table~\ref{tab:counts}. No pair occurs for $n\le 30$, and for $n=32$ the only pair found is
isomorphic to $\{T,G\}$. As a check of the generator, a separate brute-force count over all free trees on $n$ vertices
(from \texttt{gentreeg}, without contracting the matching) gives, for $n=8,10,\dots,20$, the numbers $5, 15, 49,
180, 701, 2891, 12371$ of trees with a perfect matching and $2,4,11,48,147,566,2213$ survivors of the filter; the
survivor counts agree with the first program. For $n\le 12$ no group occurs (the filter leaves $1,2,4,11$ trees at
$n=6,8,10,12$, with distinct keys), and for $n=2,4$ the only tree with a perfect matching is a path, whose
characteristic polynomial $x^2-1$ or $x^4-3x^2+1$ is reducible.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrc}
\toprule
$n$ & trees after filter & groups & trees decided exactly & reducible & pairs\\
\midrule
14 & 48 & 5 & 10 & 0 & 0\\
16 & 147 & 19 & 38 & 0 & 0\\
18 & 566 & 71 & 142 & 18 & 0\\
20 & 2\,213 & 237 & 477 & 38 & 0\\
22 & 8\,433 & 756 & 1\,530 & 134 & 0\\
24 & 35\,513 & 2\,516 & 5\,087 & 506 & 0\\
26 & 143\,683 & 5\,527 & 11\,146 & 1\,337 & 0\\
28 & 600\,829 & 15\,334 & 30\,853 & 4\,688 & 0\\
30 & 2\,552\,022 & 37\,518 & 75\,430 & 16\,936 & 0\\
32 & 10\,928\,569 & 96\,323 & 193\,671 & 62\,778 & 1\\
\bottomrule
\end{tabular}
\caption{The search of Section~\ref{sec:min}. A group is a set of at least two non-isomorphic trees that survive the
filter and agree at the three evaluation points; every tree in a group is decided exactly, and those with reducible $\phi_T$ (column five) are set aside. Cospectral pairs with
irreducible characteristic polynomial already occur at $n=14$~\cite[Example~4]{JWZ25}; the last column counts pairs
that are also generalized cospectral.}
\label{tab:counts}
\end{table}

A second program, written separately and sharing no code with the first, uses a different encoding and generates
fewer trees: besides pruning by the same two roots, it never builds a tree with two isomorphic branches at a vertex
or a tree whose two halves at a central edge are isomorphic. Both kinds have a nontrivial automorphism, and a graph
with a nontrivial automorphism $\sigma$ has reducible characteristic polynomial: the vectors fixed by $\sigma$ form a
rational $A$-invariant subspace of dimension strictly between $0$ and $n$. So the omission is safe, and it accounts for
the difference in counts ($10\,728\,151$ trees at $n=32$ against $10\,928\,569$ in Table~\ref{tab:counts}). The
program compares $F$ and $Z$ evaluated at a single argument modulo $2^{64}$ before deciding collisions exactly; its
pruning of partially assembled branches, the invertibility needed in its modular elimination and its integer
overflow bounds are justified in Part~III of the supplementary file \texttt{proofs/proof.md}. It reaches the same
conclusion for $n\le 32$. It also reports no
pair at $n=34$; we have not checked this independently and do not use it.

\section{Where the known criteria fail}\label{sec:remarks}

Let $T,G$ be the pair of Theorem~\ref{thm:pair}. Both walk matrices are invertible with
$|\det W(T)|=|\det W(G)|=2^{16}\cdot 97^4\cdot 157$, and both have Smith normal form
\[
\operatorname{diag}\bigl(\underbrace{1,\dots,1}_{16},\underbrace{2,\dots,2}_{14},\,2\cdot 97^2,\,2\cdot 97^2\cdot 157\bigr).
\]
So $2^{-16}\det W(T)$ is odd but not square-free, and the Smith normal form differs from the shape
$\operatorname{diag}(1,\dots,1,2,\dots,2,2d)$ of Yang and Wang~\cite{YW24} exactly because the prime $97$ divides two
invariant factors. Likewise, writing $\Delta(\cdot)$ for the discriminant of a
polynomial, $2^{-16}\sqrt{\Delta(T)}=\Delta(g)=2^2\cdot 37\cdot 97^2\cdot 1031399\cdot
2999047\cdot 1960883147711$, which is neither odd nor square-free, so the criterion of~\cite[Theorem~2]{JWZ25} does not
apply either, as it must not.

The matrix $Q=(W(G)W(T)^{-1})^T$ is rational orthogonal with $Qe=e$ and $Q^TA(T)Q=A(G)$, and the least positive
integer $\ell$ with $\ell Q$ integral, the level of $Q$, is $97$. The level always divides the last invariant factor
of $W(T)$~\cite[Lemma~2.3]{QWWZ21}, here $2\cdot97^2\cdot157$, and the arithmetic criteria work by excluding its
prime divisors one at a time. An odd prime $p$ with $p\,\|\,\det W$ cannot divide the level (a lemma of Wang, as stated in~\cite[Lemma~2.4]{QWWZ21}),
which disposes of $157$, and~\cite[Theorem~2.8(i)]{QWWZ21} (Theorem~1.2(i) of the published version~\cite{QWWZ23}) controls odd primes at which $W$ has rank $n-1$. At $97$
neither applies: $97$ divides two invariant factors, so $W(T)$ has rank $30=n-2$ over $\F_{97}$, and $97$ is the
level.

\begin{question}
For which even $n$ does a pair of non-isomorphic generalized cospectral trees with irreducible characteristic
polynomial exist on $n$ vertices? Is the set of such $n$ larger than $\{32\cdot2^j:j\ge0\}$?
\end{question}

By Proposition~\ref{prop:min}, up to $30$ vertices the spectrum of the complement separates every cospectral pair
of trees with irreducible characteristic polynomial, although such cospectral pairs occur from $14$ vertices
on~\cite[Example~4]{JWZ25}. The pair $\{T,G\}$ is the first it fails to separate.

\section{Data and code}\label{sec:data}

The computations are in the folder \texttt{dgs-irreducible-trees} of the repository
\url{https://github.com/jvvk/mathematics}. The verification scripts for Sections~\ref{sec:pair},
\ref{sec:family} and~\ref{sec:remarks} use SymPy, FLINT and NetworkX, one for each group of facts (the pair and its
polynomials, the arithmetic of Section~\ref{sec:family} with the cases $j=1,2$, the Smith normal form, the level, and
the discriminant). The search of Section~\ref{sec:min} is a C program with a Python post-processor, a resumable driver script,
and the brute-force cross-check. A mutation suite plants wrong values in the verification scripts and checks that each
is rejected. The second search is alongside it, with its own verification script, which recomputes the
four polynomials of Proposition~\ref{prop:polys} by Newton's identities using only Python integers.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra), given the question and the papers cited
above, found the pair, the proof of Theorem~\ref{thm:family} and the second search program, and in a separate run refereed the paper. Anthropic's Claude
(Opus~5.5) checked the proofs line by line, wrote the first search program and the verification scripts, computed the
invariants in Section~\ref{sec:remarks}, searched the literature and wrote the text. Claude Fable, run separately, checked the paper and recomputed its
numbers with its own code; its findings are incorporated. The author is responsible for the
content.


\begin{thebibliography}{99}
\bibitem{AM26} S.~Akbari and K.~Mallahi-Karai, An infinite family of trees with irreducible characteristic
polynomials, preprint, arXiv:2607.23162 (2026).
\bibitem{GM76} C.~D.~Godsil and B.~D.~McKay, Some computational results on the spectra of graphs, in
\emph{Combinatorial Mathematics IV}, Lecture Notes in Math. 560, Springer, Berlin, 1976, 73--92,
doi:10.1007/BFb0097370.
\bibitem{JWZ25} Y.~Ji, W.~Wang and H.~Zhang, Generalized spectral characterization of signed trees,
\emph{Electron. J. Combin.} 32(2) (2025), \#P2.18, doi:10.37236/12423.
\bibitem{Mey90} H.~Meyn, On the construction of irreducible self-reciprocal polynomials over finite fields,
\emph{Appl. Algebra Engrg. Comm. Comput.} 1 (1990), 43--53, doi:10.1007/BF01810846.
\bibitem{MM11} C.~McLeman and E.~McNicholas, Spectra of coronae, \emph{Linear Algebra Appl.} 435(5) (2011),
998--1007, doi:10.1016/j.laa.2011.02.007.
\bibitem{MP14} B.~D.~McKay and A.~Piperno, Practical graph isomorphism, II, \emph{J. Symbolic Comput.} 60 (2014),
94--112, doi:10.1016/j.jsc.2013.09.003.
\bibitem{OEIS} OEIS Foundation Inc., The On-Line Encyclopedia of Integer Sequences, sequence A000055 (number of
trees with $n$ unlabelled nodes), \url{https://oeis.org/A000055}, accessed 2 January 2027.
\bibitem{QWWZ21} L.~Qiu, W.~Wang, W.~Wang and H.~Zhang, Smith normal form and the generalized spectral
characterization of graphs, preprint, arXiv:2108.00592v1 (2021); we cite its numbering.
\bibitem{QWWZ23} L.~Qiu, W.~Wang, W.~Wang and H.~Zhang, Smith normal form and the generalized spectral
characterization of graphs, \emph{Discrete Math.} 346(1) (2023), 113177, doi:10.1016/j.disc.2022.113177.
\bibitem{Sch73} A.~J.~Schwenk, Almost all trees are cospectral, in \emph{New Directions in the Theory of Graphs}
(F.~Harary, ed.), Academic Press, New York, 1973, 275--307.
\bibitem{vDH03} E.~R.~van Dam and W.~H.~Haemers, Which graphs are determined by their spectrum?, \emph{Linear
Algebra Appl.} 373 (2003), 241--272, doi:10.1016/S0024-3795(03)00483-X.
\bibitem{Wan13} W.~Wang, Generalized spectral characterization of graphs revisited, \emph{Electron. J. Combin.}
20(4) (2013), \#P4, doi:10.37236/3748.
\bibitem{Wan17} W.~Wang, A simple arithmetic criterion for graphs being determined by their generalized spectra,
\emph{J. Combin. Theory Ser. B} 122 (2017), 438--451, doi:10.1016/j.jctb.2016.07.004.
\bibitem{WX06} W.~Wang and C.-X.~Xu, A sufficient condition for a family of graphs being determined by their
generalized spectra, \emph{European J. Combin.} 27(6) (2006), 826--840, doi:10.1016/j.ejc.2005.05.004.
\bibitem{YW24} J.~Yang and W.~Wang, An improved condition for a family of trees being determined by their
generalized spectrum, \emph{Discrete Math.} 347 (2024), 113956, doi:10.1016/j.disc.2024.113956.
\bibitem{YLL25} Q.~Yu, Y.~Li and F.~Liu, Constructing cospectral graphs with irreducible characteristic
polynomials, \emph{Linear Algebra Appl.} 720 (2025), 139--151, doi:10.1016/j.laa.2025.04.019.
\bibitem{YLZH21} Q.~Yu, F.~Liu, H.~Zhang and Z.~Heng, Note on graphs with irreducible characteristic polynomials,
\emph{Linear Algebra Appl.} 629 (2021), 72--86, doi:10.1016/j.laa.2021.07.013.
\bibitem{Zhu26} C.~Zhu, Main-factor allocation and coronal realizability for generalized cospectral mates of
trees, preprint, arXiv:2608.24137v2 (2026).
\end{thebibliography}
\end{document}